\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]

\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\prf}[1]{\phantomsection\label{pr:#1}}
\newcommand{\linkpf}[1]{\hyperref[#1]{\ref*{#1}}\enspace\hyperref[pr:#1]{p.~\pageref*{pr:#1}}}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\title[Two sets in a Ptolemaic space]{Sharp two-set inequalities for every power of a Ptolemaic distance}
\hypersetup{pdftitle={Sharp two-set inequalities for every power of a Ptolemaic distance},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
For $p>0$ and positive masses on disjoint sets of sizes $a,b\ge2$, the product of their two mean internal $p$th powers of distance divided by the square of their mean cross power has supremum
$\max\{1,2^p(1-1/a)(1-1/b)\}$ over Ptolemaic spaces. We determine all cases of attainment, the best negative-type exponent for each sign pattern and the supremum of the second eigenvalue under arbitrary positive fields. We classify simultaneous near equality in uniform matroid contractions. For every fixed number of points at least five, the excess of the critical exponent over its universal value controls the distance to a complete split linearly, even without a separation hypothesis. On four points we prove the sharp quadratic lower bound. The proof combines an inverse estimate at small cardinalities with deletion at a stationary pair of masses.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\noindent\begin{tabularx}{\linewidth}{@{}p{.28\linewidth}Xl@{}}
\toprule Hypotheses&Conclusion&Result / proof\\\midrule
Two sets, any $p>0$&Optimal quotient and all equality cases&\linkpf{ratio}\\
Signs of sizes $a\le b$&Sharp exponent for this pattern&\linkpf{sign}\\
$n$ labels, arbitrary fields&Sharp spectral bound&\linkpf{spect}\\
$m\ge5$ metric points&Global linear stability of the exponent&\linkpf{stable}\\
Four metric points&Sharp quadratic stability&\linkpf{four}\\
Uniform matroid links&Simultaneous near equality&\linkpf{together}\\
Colliding points, $0<p<2$&Decomposition of the limiting form&\linkpf{coll}\\\bottomrule
\end{tabularx}

\section{How large can the two internal means be?}
Sample twice independently in each of two groups. If the groups are far apart internally but close to one another, the four distances across the groups must account for both internal distances. The constraint is Ptolemy's inequality
\begin{equation}\label{pt}
 d_{ik}d_{jl}\le d_{ij}d_{kl}+d_{il}d_{kj}.
\end{equation}
It holds, for example, in every Euclidean space. Summing it gives a factor two at power one. With finitely many labels the probability of sampling one label twice matters, even when the masses can vary freely.

Call $d$ a \emph{Ptolemaic array} if it is symmetric, zero on the diagonal, positive elsewhere and satisfies \eqref{pt} in every order. No triangle hypothesis is needed. Multiplying $d_{ij}$ by $s_i s_j$ with $s_i>0$ preserves \eqref{pt}. Making any one row equal to one off its diagonal leaves a Ptolemaic metric on the other labels, by \eqref{pt} through that row. Conversely adjoining such a row and column to a Ptolemaic metric gives an array.

Write $W_{ij}=d_{ij}^p$, $p>0$, $W(u,v)=u^\top Wv$, $T=2^p$, and $g(a)=1-1/a$. For a partition $A,B$ write $D$ for the array with entries $\sqrt2$ within parts off the diagonal and one across. It satisfies \eqref{pt} since the three products on a mixed quartet are either equal or proportional to $2,1,1$.

\begin{theorem}\label{ratio}
For positive masses $u,v$ supported respectively on disjoint $A,B$ of sizes $2\le a\le b$, put $M=Tg(a)g(b)$. Then
\begin{equation}\label{r}
 R=\frac{W(u,u)W(v,v)}{W(u,v)^2}\le\max(1,M).
\end{equation}
This is the supremum even for metrics. For $M<1$ the inequality is strict. For $M\ge1$ equality holds precisely when $d_{ij}=s_i s_jD_{ij}$ on the union and $s_i^p u_i$, $s_j^p v_j$ are constant separately on their parts, with one exception. For $a=b=p=2$ equality requires and suffices that \eqref{pt} be tight for the internal product and $(u_i W_{ij}v_j)_{i\in A,j\in B}$ have equal row sums and equal column sums.
\end{theorem}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.86cm,y=.86cm]
\fill[PaleBlue,rounded corners] (0,0) rectangle (6,4.6);
\fill[PaleTeal,rounded corners] (6.35,0) rectangle (12.7,4.6);
\node[Blue] at (3,4.18){\textbf{Two approaching pairs}};
\node[Teal] at (9.525,4.18){\textbf{A split on all labels}};
\foreach \x in {1.5,4.5}{
 \draw[very thick,Rust,dashed] (\x,1.9)--(\x,2.6) node[midway,right]{$\varepsilon$};
 \fill[Blue] (\x,2.6)circle(3.6pt);
 \fill[Teal] (\x-.115,1.785) rectangle (\x+.115,2.015);
}
\draw[Blue,thick] (1.5,2.6)--(4.5,2.6) node[midway,above]{$1$};
\draw[Teal,thick] (1.5,1.9)--(4.5,1.9) node[midway,below]{$1$};
\draw[thin,Ink] (1.6,2.58)--(4.4,1.92) (1.6,1.92)--(4.4,2.58);
\node at (3,.52){$\displaystyle R=(1+\varepsilon^p)^{-2}$};
\foreach \i in {0,1,2}{
 \coordinate (a\i) at ({8+0.98*cos(120*\i)},{2.47+.98*sin(120*\i)});
}
\foreach \j in {0,1,2,3}{
 \coordinate (b\j) at ({11+1.22*cos(45+90*\j)},{2.47+1.22*sin(45+90*\j)});
 \foreach \i in {0,1,2}{\draw[Ink!38] (a\i)--(b\j);}
}
\draw[thick,Blue] (a0)--(a1)--(a2)--cycle;
\draw[thick,Teal] (b0)--(b1)--(b2)--(b3)--cycle (b0)--(b2) (b1)--(b3);
\foreach \i in {0,1,2}{\fill[Blue] (a\i) circle(3.5pt);}
\foreach \j in {0,1,2,3}{\fill[Teal] ($(b\j)+(-.11,-.11)$)rectangle($(b\j)+(.11,.11)$);}
\node[Blue] at (7,2.47){$\sqrt2$};
\node[Teal] at (12.25,2.47){$\sqrt2$};
\node[fill=PaleTeal,inner sep=1pt] at (9.53,2.47){$1$};
\node at (9.52,.52){$\displaystyle R=2^p\cdot\frac23\cdot\frac34=2^{p-1}$};
\end{tikzpicture}
\caption{Circles and squares carry uniform masses within each group. On the left all unmarked distances are one. Negligible extra masses give the same limit for larger sets. On the right every thin cross edge has length one. For three against four the two bounds meet at $p=1$.}\label{pic}
\end{figure}
\noindent
The exponent where $M=1$ detects a change of inertia. A second nonnegative eigenvalue gives an eigenvector $u-v$ with both signs by Perron's theorem. Testing against its parts gives $W(u,u),W(v,v)\ge W(u,v)$, which forces $R\ge1$. In particular, on $n\ge4$ labels the universal endpoint is
\begin{equation}\label{threshold}
 p_n=-\log_2[g(\lfloor n/2\rfloor)g(\lceil n/2\rceil)].
\end{equation}
At $p_n$ continuity gives at most one positive eigenvalue. The split has a zero eigenvalue there and two positive eigenvalues above it, by restriction to part constants.

Baker, Huh, Kummer and Lorscheid \cite{bhkl} formulated the threshold problem and identified $q(n)=P(n-1)$. They obtained $n=4,5$, and \cite{erc} obtained $n=6,7$. The September manuscript \cite{ep} proves the all-size negative-type bound. We give the part of its inverse argument used below, including the equality step. The two-set problem also asks for the size of the violation beyond the threshold, separately for each imbalance. The large-power estimate in \cite{prod} and the field and deletion arguments in \cite{ent} are useful here. The difficulty occurs when $p<1$ and both sets can grow. We stop the inverse argument when it ceases to be compatible with deletion, and delete mass coordinates in the opposite direction to cover the rest.
\section{A bound with two free labels}
Fix $a$ labels, let $H=W_{AA}$, $Z=W_{AB}$ and write $F=Z^\top H^{-1} Z$. Suppose $H$ and every one-label enlargement have just one positive eigenvalue and all others strictly negative. Then $F_{jj}>0$ by the Schur complement. For $L(x,y)=x^\top H^{-1}y$, the columns of $Z$ lie in the same positive cone as $Hu$ since $L(Hu,Z_j)>0$. Diagonalizing the form to $x_0^2-\|x'\|^2$ gives reverse Cauchy--Schwarz on that cone, with equality only on a common ray. Hence
\begin{equation}\label{rev}
 F_{jl}\ge\sqrt{F_{jj}F_{ll}},\qquad W(u,u)v^\top Fv\le W(u,v)^2 .
\end{equation}
The useful estimate involves two free labels at a time.
\begin{lemma}\label{pole}
Put $k_a=(Tg(a)-1)_+$. In each of the following ranges the stated inertia hypotheses hold and, for $j\ne l$,
\begin{equation}\label{twop}
 W_{jl}\le F_{jl}+k_a\sqrt{F_{jj}F_{ll}}.
\end{equation}
The ranges are $a=2,\ T\le4$ and $a=3,\ 2<T\le3$, together with
\[
 a\ge3,\quad T\le2,\quad (a-2)T\le a
\]
in the last of which we assume strict inertia for all arrays through order $a+2$ at this power. When $k_a>0$ and $(a-2)T<a$, equality forces the split $A\mid\{j,l\}$ up to fields in the following cases: $a=2,T<4$; $a=3,T=9/4$; or $T\le2$.
\end{lemma}
\begin{proof}
For $a=2$ label the anchors $1,2$ and set $x=d_{1j}d_{2l}$, $y=d_{1l}d_{2j}$. Multiplication by $W_{12}$ reduces the claim to
\[
 (x+y)^p\le x^p+y^p+2k_2(xy)^{p/2}.
\]
Use subadditivity or the two-summand inequality of \cite[Section 2]{erc} for $1\le p\le2$, strict unless $x=y$ for $1<p<2$. Equality then gives $d_{12}d_{jl}=2x=2y$, precisely the indicated split. The two- and three-label inertias follow by scaling to constant off-diagonal entries.

For $a=3$ and $2<T\le3$ normalize one anchor to a unit row. The four-label inertia is strict because any triangle raised to $p/2<1$ is nondegenerate and hence has positive definite rooted Euclidean Gram matrix. Elimination of the unit row and a root gives minus twice that rooted Gram matrix, so eliminating the third anchor leaves $-2S$ for the two free labels, in the notation of \cite[Proposition 4.3]{erc}. That proposition gives \eqref{twop} with $k_3=2T/3-1$. For $T=9/4$ its proof increases the free distance to the upper endpoint, strictly decreasing $S_{jl}$. Equality therefore gives a tight triangle, possibly after inversion at an anchor. The equality criterion in \cite[Appendix A, end of the geodesic proof]{erc} gives the equal three-branch star after inversion with the two free labels as poles. In this normalization the three other labels are at pairwise distance two and unit distance from the poles, whose mutual entry is one. This is the asserted split, since inversion merely changes the unit row and fields.

We give the inverse argument of \cite{ep} for the remaining range. Write $G$ for the matrix on the $a+2$ labels and $Q=G^{-1}$. Every inverse pair block is negative definite by Schur complementation against its complement. The correlations
\[
 \rho_{ij}=Q_{ij}/\sqrt{Q_{ii}Q_{jj}}
\]
are invariant under fields. Inverting the two by two Schur complement shows that \eqref{twop} says $\rho_{jl}\ge-k_a$.

Induct on $a$, using the first case as base. Take a most negative entry $-\gamma$ among the correlations and suppose $\gamma>k_a$, or $\gamma=k_a>0$ with $(a-2)T<a$ for the equality analysis. Deleting a third label whose correlations to this pair are $-s,-t$ gives negative magnitude
\[
 (\gamma-st)/\sqrt{(1-s^2)(1-t^2)}
\]
by the rank-one update of $Q$. If $st\le0$ this is at least $\gamma>k_{a-1}$. If $s,t>0$ it is at least $(\gamma-st)/(1-st)\ge\gamma/(1+\gamma)>k_{a-1}$, since $s,t\le\gamma<1$ and, for $k_{a-1}>0$,
\[
 k_a/(1+k_a)-k_{a-1}
 =\frac{(T-1)(a-(a-2)T)}{T(a-1)} .
\]
Either contradicts induction. Thus both inverse entries to every third label are positive.

Normalize one chosen pole as the unit row and use the other as root. Write $\ell_i$ for root distances, $r_i=\ell_i^p$ and $C_{ih}=(r_i+r_h-W_{ih})/2$ on the remaining labels. Then $C\succ0$ by elimination. Block inversion gives the two incident vectors $C^{-1}r/2,C^{-1}{\bf1}/2$ and
\begin{equation}\label{inv}
 -\gamma=\frac{2-\mu}{\sqrt{({\bf1}^\top C^{-1}{\bf1})(r^\top C^{-1}r)}},\qquad
 \mu=r^\top C^{-1}{\bf1}.
\end{equation}

Here is the packing step. With $w_i=r_i(C^{-1}{\bf1})_i>0$, triangle inequalities give $Bw\le{\bf1}$, where $B_{ii}=1$ and $2B_{ih}=1+z^p-(1+z)^p$ for $z=\ell_i/\ell_h$, $i\ne h$. We claim
\begin{equation}\label{pack}
 \sum w_i\le\max\{2,2/(2-Tg(a))\}.
\end{equation}
At $p=1$ this follows from $B=I$. Otherwise maximize the sum over $w\ge0$, $Bw\le{\bf1}$. A maximizing vertex has a smaller support, where one restricts the constraints and inducts from one label, or all rows are tight. In the latter case $w_i$ decreases as $\ell_i$ increases, since the off-diagonal function increases and extending it to the diagonal leaves the positive correction $(T/2)I$.

Set $\beta=p(1-T/2)/(T-1)$. The tangent at zero to $\log((1+e^x)^p-e^{px})$ gives
$(1+z)^p-z^p\le(T-1)z^{-\beta}$.
Indeed the second derivative has sign $1-(1-p)t^p-pt^{p-1}<0$ for $t=z/(1+z)$ by weighted arithmetic-geometric means. For $m=\sum w_i$, row $i$ gives
\[
 (m+Tw_i-2)\ell_i^\beta\le(T-1)\sum_h w_h\ell_h^\beta.
\]
Sum over $i$. If $m>2$, the coefficient $a(T-1)-T$ on the right after rearrangement must be positive. Opposite ordering bounds $\sum w_h\ell_h^\beta$ by $(m/a)\sum\ell_h^\beta$, proving \eqref{pack}.

Since $\mu>2$, Cauchy--Schwarz in \eqref{inv} gives $\gamma\le1-2/\mu\le k_a$. In equality $r$ is constant. The columns of $B$ now have the same sum and \eqref{pack} forces every row tight. The vector is positive, so every distance between the remaining labels equals the sum of the two lengths. This is the split in the pole normalization. Once the bound is proved any equality pair is a most negative pair.
\end{proof}
\section{Summation and deletion}
\prf{ratio}
\begin{proof}[Proof of Theorem \ref{ratio}]
We induct on $a+b$. In the range $T\le2$, $(a-2)T\le a$, the extra inertia assumption in Lemma \ref{pole} holds for $a\ge3$. For $a=3,4$ the balanced products $Tg(\lfloor(a+2)/2\rfloor)g(\lceil(a+2)/2\rceil)$ are strictly below one. For $a\ge5$ use
\[
 T g(\lfloor(a+2)/2\rfloor)g(\lceil(a+2)/2\rceil)
 \le \frac{a}{a-2}\left(\frac{a}{a+2}\right)^2<1 .
\]
Here $\log g$ is concave. Since $a+2<a+b$, induction excludes a second nonnegative eigenvalue by the sign test following Theorem \ref{ratio}. A singleton sign cannot occur in that test.

Whenever Lemma \ref{pole} applies put $t_j=v_j\sqrt{F_{jj}}$, $L=\sum t_j$ and $k=k_a$. Summing \eqref{twop} only off the diagonal gives
\begin{align}
 W(v,v)&\le v^\top Fv+k L^2-(1+k)\sum_j t_j^2 \notag\\
 &\le v^\top Fv+\big[(1+k)g(b)-1\big]L^2 .\label{sum}
\end{align}
By \eqref{rev}, $L^2\le v^\top Fv$. This proves \eqref{r} and strictness for $M<1$. If $a=2$ and $p>2$, convexity gives
\[
 (x+y)^p\le (T/4)(x^{p/2}+y^{p/2})^2 .
\]
Thus \eqref{sum} applies to $(4/T)W(v,v)$ with $k=1$ and the original $F$. This gives $R\le (T/4)2g(b)=M$.

Consider equality. If $M>1$ the coefficient in \eqref{sum} is positive, except in the rescaled case with $b=2$. Thus all $t_j$ coincide and equality in \eqref{rev} makes the columns proportional. In the exception strict convexity requires $x=y$, also giving proportionality. For $M=1$ the pair equalities of Lemma \ref{pole} give proportionality as well, except for $a=b=p=2$. Indeed for $a\ge3$ we have $T\le1/g(a)^2<a/(a-2)$, and $a=3,T>2$ forces $b=3,T=9/4$.

Scale the cross entries to one, adjusting the masses inversely by the powered fields. Then $F$ is constant, so the pair equalities force $W_{jl}=w$ constant off the diagonal on $B$. Each internal entry on $A$ is at most $T/w$ by Ptolemy. With probability masses this gives $W(u,u)\le (T/w)g(a)$ and $W(v,v)\le w g(b)$, forcing both internal arrays constant and both masses uniform. A final pair of reciprocal fields gives $D$. For $a=b=p=2$, set $P_{ij}=u_iW_{ij}v_j$. The numerator is at most $4(\sqrt{P_{11}P_{22}}+\sqrt{P_{12}P_{21}})^2$ in local indices. The two arithmetic-geometric mean equalities give precisely the stated condition.

It remains to cover $a\ge3$ outside the ranges just treated. There
\begin{equation}\label{gate}
 Tg(a-1)g(b)\ge1.
\end{equation}
For $a=3$ use $T>3$. For $a\ge4$ we have $T>a/(a-2)$ and $g(a-1)g(a)=(a-2)/a$. Maximize $R$ on the product of the two closed probability simplices. The denominator stays positive. A missing coordinate gives a strict bound by induction since $M>1$. At an interior maximum, homogeneity and stationarity give
\[
 h_i=\frac{u_i(Wu)_i}{W(u,u)}=\frac{u_i(Wv)_i}{W(u,v)},\qquad \sum_{i\in A}h_i=1 .
\]
Remove a least $h_i\le1/a$ without changing the other masses. The resulting quotient is
\[
 R\frac{1-2h_i}{(1-h_i)^2}\ \ge\ R\frac{g(a-1)}{g(a)} .
\]
By induction and \eqref{gate} it is at most $Tg(a-1)g(b)$. This proves the bound. Equality requires all $h_i=1/a$ and permits every deletion. The smaller splits agree because $b\ge3$ and all entries on $B$ fix its fields uniquely from their pairwise products. Cross entries then fix each remaining field and every pair survives some deletion. The mass conditions agree for the same reason.

Finally $D$ realizes $M$. Two pairs of opposite labels at distance $\varepsilon$ with all other distances one satisfy both triangle and Ptolemy. Equal masses on these pairs give $R=(1+\varepsilon^p)^{-2}$, and positive extra masses can tend to zero. This proves sharpness.
\end{proof}
\section{Signs and fields}
For a metric, $p$-negative type means $W(c,c)\le0$ whenever $\sum c_i=0$. The following statement retains the sign counts, including very unequal counts.
\begin{theorem}\label{sign}
For a positive part on $a$ points and a negative part on $b$ points, $1\le a\le b$, $b\ge2$, the largest universal exponent is
\[
 p_{a,b}^{\rm sign}=\log_2\frac{(a+1)b}{a(b-1)} .
\]
Below this exponent the inequality is strict. At the exponent and $a+b\ge4$, equality requires, up to scale, distance two within the $b$-part and one elsewhere, with uniform masses separately on the two parts. When $a=b$ either part may have distance two. For $a+b=3$ equality means a degenerate triangle with the singleton in the middle and the two outer masses inversely proportional to their distances from it.
\end{theorem}
\prf{sign}
\begin{proof}
Normalize the two parts $u,v$ to probabilities. Set $A=W(u,u)$, $B=W(v,v)$, $C=W(u,v)$. Adjoin a unit row and place $|A-B|/2$ at that label on the side of the smaller internal mean. The two internal energies now equal $\max(A,B)$ and the cross energy is $C+|A-B|/2$. Thus $A+B\le2C$ is precisely the quotient bound one. If $A=B$ use the original supports, where strictness holds (two singletons are immediate). For unequal means the larger possible product of the two $g$ factors is $g(a+1)g(b)$ since $g(k+1)/g(k)$ decreases. Theorem \ref{ratio} applies, with a singleton side giving strictness directly.

At equality normalize the split back to a unit row. All fields in each of the two remaining groups are constant, and the group opposite the unit row has twice the other distances internally. Substitution of the stated uniform masses gives $g(a)+Tg(b)-2$, proving sharpness. The metric satisfies Ptolemy by the unit-row construction. With three points the ordinary triangle inequality and equality in the weighted variance bound on a line give the stated barycentric condition.
\end{proof}

\begin{corollary}\label{univ}
For $m\ge3$ the universal exponent is $P(m)=p_{m+1}$. For $m\ge4$ equality requires a complete split as in Theorem \ref{sign}, with the augmented sizes as equal as possible. The nullspace on the zero-sum subspace has dimension one in equality. Equivalently at $p_n$, $n\ge5$, singular arrays are exactly field changes of most balanced splits.
\end{corollary}
\begin{proof}
The balanced product increases strictly with the total size. A null vector for the centered form must therefore use all points, which also proves simplicity. For the array formulation adjoin a unit row. Eliminating this row and a root gives the hyperbolic plane and minus twice the rooted Gram matrix, congruent on the latter block to the restriction of $W$ to zero-sum vectors.
\end{proof}

\begin{theorem}\label{spect}
On $n\ge4$ labels take a positive field $x$ and the reversible transition matrix $P_{ij}=W_{ij}x_j/(Wx)_i$. The supremum of its second largest eigenvalue over arrays and fields is
\[
 \Lambda=\max\{0,\ (\sqrt{2^{p-p_n}}-1)/(\sqrt{2^{p-p_n}}+1)\}.
\]
For $p>p_n$ equality requires a most balanced split after fields. In split coordinates the field is constant on each side and the two internal energies are equal. These conditions suffice.
\end{theorem}
\prf{spect}
\begin{proof}
Write $\mu_{ij}\propto x_i W_{ij}x_j$ for the pair probability and $\E$ for expectation under its marginal. For a second eigenvector $f=u-v$ with disjoint positive and negative parts and eigenvalue $\lambda>0$, let $c=\mu(u,v)$, $m=\E u=\E v$. Testing the centered $|f|$ in the variational bound gives $4c\le4(1-\lambda)m^2$, by subtracting the equation for $f$. Also $\sqrt{\E u^2\,\E v^2}\ge2m^2$ by Cauchy--Schwarz on the two parts. Hence
\[
 \sqrt R=\frac{\sqrt{(c+\lambda\E u^2)(c+\lambda\E v^2)}}c
 \ge 1+\frac{2\lambda m^2}c\ge\frac{1+\lambda}{1-\lambda}
\]
for masses $xu,xv$ (coordinatewise products). Theorem \ref{ratio} proves the claim. Equality forces full support, constant absolute value and the asserted split fields. Conversely the two-state chain on the parts with equal internal energies has the displayed eigenvalue. Below threshold, concentrating $x$ at one label gives a limiting star transition matrix with eigenvalue zero of multiplicity $n-2$. At threshold apply Corollary \ref{univ} or the four-label criterion.
\end{proof}
\section{Stability without a separation assumption}
For an $m$-point metric let $\wp(d)$ be the supremum of its negative-type powers, allowing infinity. Write $\Delta(d)$ for the minimum of $\max_{i<j}|\log(d_{ij}/S_{ij})|$ over scaled, relabelled extremal splits of Corollary \ref{univ}. The local stability problem for the centered eigenvalue is studied in \cite{stab}. Here we use the first power of failure as the defect. A collision can make an eigenvalue small for reasons unrelated to the critical exponent.

\begin{theorem}\label{stable}
For each $m\ge5$ there are $0<c_m\le C_m<\infty$ such that
\[
 c_m\min(1,\Delta(d))\le \min(1,\wp(d)-p_{m+1})
 \le C_m\min(1,\Delta(d))
\]
for every $m$-point Ptolemaic metric.
\end{theorem}

We first explain why a collision cannot approach this minimum. If $d^q$ is conditionally negative semidefinite, it is squared Euclidean distance by the rooted Gram construction. Then $d^p$ is strictly conditionally negative for $0<p<q$. Indeed integrate $1-e^{-t d^q}$ against a positive multiple of $t^{-1-p/q}\dd t$. The Gaussian matrix is positive semidefinite by its exponential series after diagonal scaling and tends to the identity as $t\to\infty$. Thus at a finite $\wp(d)$ the centered form is singular by continuity.
\begin{lemma}\label{coll}
Let a sequence of metrics on a fixed finite set satisfy Ptolemy, with diameters one and powers $p_i\to p\in(0,2)$. After passage to a subsequence the powered forms on zero-sum vectors, in suitable varying bases, converge to a direct sum of zero-sum forms of Ptolemaic metrics at $p$. If a pair coalesces, each summand has fewer points. Every summand is a limit of restrictions divided in distance by a common scale.
\end{lemma}
\prf{coll}
\begin{proof}
Take the classes of zero limiting distance as children of the full set. Recurse inside each nonsingleton child after dividing by its diameter. There are only finitely many steps. For each node $S$ of diameter $r$ choose one representative per child, and take differences of their unit vectors against the first, divided by $r^{p_i/2}$. Induction over the tree shows these differences form a basis. Each diagonal block tends to the asserted form.

For a descendant of relative diameter $s\to0$, in the ancestor scale the unnormalized mixed difference is $O(s^{\min(1,p_i)})$ by the metric inequality. This vanishes after division by $s^{p_i/2}$. For disjoint nodes work in their least common ancestor scale, with diameters $r,s\to0$. The four cross distances $a,b,c,d$ in row order lie in a compact subinterval of $(0,\infty)$ and $|ad-bc|\le rs$ by Ptolemy in both orders. Thus $|a^{p_i}d^{p_i}-b^{p_i}c^{p_i}|=O(rs)$. Subtracting the product of the two first differences from the determinant, or expanding about $a^{p_i}$, gives $|a^{p_i}+d^{p_i}-b^{p_i}-c^{p_i}|=O(rs)$. Divide by $(rs)^{p_i/2}$ to conclude. The strict upper bound two on $p$ is essential in these estimates.
\end{proof}
\prf{stable}
\begin{proof}[Proof of Theorem \ref{stable}]
If $\wp(d_i)\to p_{m+1}$, normalize diameters and pass to a convergent subsequence. A collision makes all the limiting blocks in Lemma \ref{coll} strictly negative by the strict decrease of $p_n$, contradicting singularity. Thus the limit is an extremal split by Corollary \ref{univ}. It remains to compare the two defects near each split.

Adjoin a unit row and use fixed fields to put the reference array in the form $D$ with part sizes $a,b\ge3$. Let $h$ be the log change of each entry. Keep the augmented row fixed and one other edge fixed by overall scaling of the metric, so $\|h\|_\infty$ is comparable to $\Delta$ locally. The active quartet inequalities in these coordinates have linear parts
\[
 L_{ik;jl}(h)=\tfrac12(h_{ij}+h_{il}+h_{kj}+h_{kl})-h_{ik}-h_{jl},
 \qquad i,k\in A,\ j,l\in B
\]
for distinct pairs. They give $L\ge-O(\|h\|^2)$. Their common kernel consists of fields $h_{ij}=z_i+z_j$. Indeed subtract equations for two row pairs sharing one row. The difference of two cross rows has constant sum on every column pair, hence is constant since $b\ge3$. Thus the cross block is additive. After subtracting fields the two internal blocks must be opposite constants, again fields. Our fixed entries kill every field. By compactness of the unit sphere, $\sum L\ge c\|h\|$ for all sufficiently small admissible changes, with $c>0$.

Put $p_*=p_{m+1}$ and let $\lambda$ be the simple eigenvalue vanishing at $(0,p_*)$ for the augmented powered array. Its null vector is constant on the two parts with total masses $U,-V$, where $2^{p_*/2}g(a)U=V$ and $2^{p_*/2}g(b)V=U$. Normalize it to unit length. The first variation in $h$ is
\[
 p_*UV\big(\overline h_{AA}+\overline h_{BB}-2\overline h_{AB}\big)
 =-p_*UV\,\overline L ,
\]
with uniform averages over distinct indices. The power derivative is $UV\log 2>0$. Both formulas follow by evaluating the derivative on the null vector. The implicit function theorem gives a zero at power $p_*+\frac{p_*}{\log 2}\overline L+O(\|h\|^2)$. The other eigenvalues keep their signs, and strict descent in the power identifies this zero with $\wp(d)$. The local comparison and the preceding compactness argument prove both bounds.
\end{proof}

\subsection{Four points}
The four-point quadratic lower bound raised in \cite{stab} is sensitive to deformations invisible to all linearized tight quartets. The following coordinates also give the leading coefficient in those directions.
\begin{theorem}\label{four}
For $m=4$ and $p_*=\log_2 3$,
\[
 c\min(1,\Delta^2)\le\min(1,\wp(d)-p_*)\le C\min(1,\Delta).
\]
Both orders occur. Near each extremizer the least eigenvalue of the rooted Gram matrix at $p_*$ is comparable to $\wp(d)-p_*$ after diameter normalization. The same holds for the negative of the largest eigenvalue on the zero-sum space.
\end{theorem}
\prf{four}
\begin{proof}
In the augmented array take the two-element part as $1,2$. Use fields to make $d_{12}=\sqrt2$, $d_{1j}d_{2j}=1$ for the three remaining labels and $\prod_j d_{1j}=1$. These five linear equations on log fields are nonsingular. Write
\[
 d_{1j}=e^{x_j},\quad d_{2j}=e^{-x_j},\quad
 d_{jl}=\sqrt2\cosh(x_j-x_l)e^{-s_{jl}},\qquad \sum_j x_j=0 .
\]
Ptolemy gives $s_{jl}\ge0$ and every other inequality is strict at the reference point, so small $x,s$ subject to those conditions are allowed. Normalizing the original unit row back to ones recovers the metric up to scale. Both changes are smooth, hence $\Delta\asymp\|x\|+\|s\|$ locally.

Let $U,-V$ be the total masses of a unit null vector as above and let $v=\sum_j x_j^2/3$. The first variation in $x$ kills this vector as a vector, because the cross derivative has all row and column sums zero. Consequently no rotation term enters the second eigenvalue variation in $x$. At power $p_*$ the average powered cross entry changes by $p_*^2v/2+O(\|x\|^3)$, and the relative change in the internal mean on the three labels is $3p_*v/2-p_*\overline s+O((\|x\|^2+\|s\|)^2)$ since $\overline{(x_j-x_l)^2}=3v$. Evaluating the quadratic form and using the power derivative $UV\log 2$ gives
\[
 \wp(d)-p_*=\frac{p_*}{\log 2}
 \left(\overline s+(p_*-3/2)v\right)+o(\|s\|+\|x\|^2).
\]
Analyticity at the simple zero justifies the remainder, including mixed terms. Equivalently the first-order eigenvector correction solves the eigenvalue equation on the orthogonal complement and vanishes for the $x$ directions. Since $3^2>2^3$, the coefficient is positive. Taking $s=0$ or $x=0$ realizes the two orders. The fixed-root and centered forms differ from the nontrivial block of the augmented matrix by congruences with locally bounded norms and inverses. The eigenvalue comparison follows by least singular values. Lemma \ref{coll} gives the same global reduction as before since $p_*<2$.
\end{proof}

\section{Overlapping singular submatrices}
Wang, Cao, Li and Gao \cite[p.~35]{wang} obtained the eight-label rank bound at power one. The following argument also covers the five-label threshold, where two deletions may leave just one label of a colour.
\begin{theorem}\label{rank}
At power $p_k$, $k\ge5$, every Ptolemaic array on more than $k$ labels has rank at least $k$. This is sharp on $k+1$ labels even for metrics. If all $k$-label principal submatrices are singular, there are exactly $k+1$ labels, $k$ is odd and the array is an equal split up to fields. Its powered matrix then has full rank and two positive eigenvalues.
\end{theorem}
\prf{rank}
\begin{proof}
Suppose all $k$-label restrictions are singular and start with one such split $A,B$, $|A|\le|B|$. Add a label $z$. Delete any $j\in B$ from the enlarged set. The restriction on $A,B\setminus\{j\}$ identifies both parts because each has size at least two and the unequal opposite products on a quartet identify its two same-part pairs. Thus $z$ joins one of those parts. These choices agree for all $j$ since on a common overlap two points of $A$, one surviving point of $B$ and $z$ distinguish the choices by their products. The fields on old sites agree since pair products on three or more sites determine the factors. One incidence therefore fixes the field at $z$ for all deletions. This gives a split on $k+1$ labels. Every deletion must leave most balanced sizes. A deletion leaving a singleton would have all quartet products equal, which is impossible. Hence the two original enlarged sizes are equal. The powered array is nonsingular with two positive eigenvalues by \eqref{threshold}. A further label is impossible since every $(k+1)$-subset would have to be equally split, and their partitions on the $k$-site overlaps are uniquely determined. Indeed each pair's colour relation agrees along all single replacements avoiding it, and every triple occurs together. A bipartition cannot remain equally split after every one-point deletion.

For sharpness on $k+1$ labels take a most balanced partition with cross distances one and internal distances $2^{p_{k+1}/(2p_k)}$. These lie between one and $\sqrt2$, so the array is a Ptolemaic metric. At power $p_k$ it gives the balanced split powered at $p_{k+1}$ and has nullity one by Corollary \ref{univ}.
\end{proof}
\section{Simultaneous near equality in contractions}
Let $\mathcal R_p(d)$ be the largest quotient in Theorem \ref{ratio} over all disjoint nonempty supports in an $s$-label array. A singleton contributes zero. For $s\ge6$, write $\delta_s(d)$ for the least sup norm distance of $\log d$ off its diagonal to a balanced split in log coordinates, allowing additive fields $z_i+z_j$. Here balanced means the two sizes differ by at most one. Fix $p>p_s$ and write $M_s=2^{p-p_s}$.
\begin{proposition}\label{near}
For fixed $s,p$ as above,
\[
 M_s-\mathcal R_p(d)\asymp_{s,p}\min(1,\delta_s(d)).
\]
\end{proposition}
\begin{proof}
We first prove convergence modulo fields. In a sequence approaching the maximum, strict growth of the balanced product forces balanced supports covering every label. Pass to fixed parts. Absorb the maximizing masses into fields of the powered array and adjust the two scales so both sums on the diagonal blocks equal $\sqrt{\mathcal R_p}$ and the cross sum equals one. The entries are bounded, so extract a limit $W$. In it, writing $A_i,B_i$ for the row sums to the two parts, stationarity gives
$A_i=\sqrt{M_s}B_i$ on the first part and $B_i=\sqrt{M_s}A_i$ on the second.

No row vanishes, since removing it would give the limiting quotient on fewer labels by testing these smaller supports along the original sequence. Two labels with a zero between them have proportional rows by the two other product inequalities on each quartet. On the same side they can be combined, again contradicting the smaller bound by testing the combined masses along the sequence. On opposite sides proportionality contradicts the two stationarity equations as $M_s>1$. Thus the limit is positive off its diagonal, and Theorem \ref{ratio} gives a split.

Near a split fix a linear complement to the fields and write $h$ for the log perturbation in that complement. Its norm is comparable to $\delta_s$. Maximizing probability masses converge to the two uniform masses by uniqueness on this partition and compactness. The split partition itself is unique since a quartet with unequal products identifies its two same-part pairs and every same-part pair occurs that way. The derivative in $h$ of $\log R$ at the split with uniform masses is $-p\overline L$, with $L$ as in the proof of Theorem \ref{stable}. The same compactness argument gives $\overline L\ge c\|h\|$ on small feasible changes. At maximizing masses the derivative at the split differs by $o(\|h\|)$ when applied to $h$. The quotient there before perturbation is at most $M_s$. Taylor expansion gives the lower deficit bound. Testing the uniform masses gives the upper bound.
\end{proof}

Take positive weights $w$ on all $r$-subsets of $[n]$, $r\ge2$. Suppose $d^I_{ij}=w_{I\cup\{i,j\}}$ for $i\ne j$ outside each $(r-2)$-set $I$ gives a Ptolemaic array. This is the weak triangular condition in ordinary weights. Each link has $s=n-r+2$ labels.
\begin{theorem}\label{together}
For $s\ge6$ and $p>p_s$ there is $\epsilon_{s,p}>0$ with the following properties.
\begin{itemize}
\item If $r\ge3$ and $s$ is even, at least $1/(s+1)$ of the links have $\mathcal R_p\le M_s-\epsilon_{s,p}$.
\item If $r\ge4$ and $s$ is odd, at least $1/\binom{s+2}2$ of the links satisfy this bound.
\item For $r=3$ and odd $s$, if every deficit is at most $\epsilon\le\epsilon_{s,p}$, there is an equal split $D$ of the $s+1$ labels and fields $z_i$ with
\[
 \max_{|B|=3}\left|\log w_B-\sum_{i\in B}z_i-
       \sum_{\{i,j\}\subset B}\log D_{ij}\right|\le C_{s,p}\epsilon .
\]
\end{itemize}
Thus simultaneous equality occurs precisely for a single balanced split in rank two or the displayed pair product up to fields in rank three with odd $s$.
\end{theorem}
\prf{together}
\begin{proof}
First suppose every link is a balanced split up to fields. For $r\ge3$ fix $r-3$ sites and suppress them. Write $L_{ijk}=4\log_2 w_{ijk}$ on the remaining $s+1$ sites. With $i$ fixed the partition has signs $\sigma_{ij}=\pm1$ of row sum $0$ or $\pm1$. Thus
\[
 L_{ijk}=h_{ij}+h_{ik}+\sigma_{ij}\sigma_{ik}.
\]
Compare the expressions rooted at $i,j$ and add cyclically over $i,j,l$. This gives
\[
 (\sigma_{ij}-\sigma_{il})\sigma_{ik}
 +(\sigma_{jl}-\sigma_{ji})\sigma_{jk}
 +(\sigma_{li}-\sigma_{lj})\sigma_{lk}
\]
constant over external $k$. If an odd number of coefficients were nonzero, the constant would have absolute value at least two. Its sum would have absolute value at least $2(s-2)>6$. Each contributing row lost two opposite signs and contributes at most two in absolute value to the sum. This contradiction implies that $\sigma_{ij}\sigma_{ji}$ has product one around every triangle. It therefore equals $a_i a_j$ for signs $a_i$ by fixing one vertex. Multiply row $i$ by $a_i$ to obtain symmetric signs.

In a nonmonochromatic triangle let $ij$ be the minority edge. The identity now makes $\sigma_{ik}-\sigma_{jk}$ constant outside the triangle. Both signs still occur in each of these two rows, so the constant is zero. The endpoints agree towards every other vertex. This agreement defines an equivalence relation, by symmetry. Between classes the sign is constant for each class pair, and triangles on three classes must be monochromatic. Hence all interclass edges have one common sign. A single class contradicts balance. Each class must have at least $1+\lfloor s/2\rfloor$ members to provide enough neighbours of the other sign. There are exactly two equal classes and $s$ is odd.

For rank four each suppression of one site therefore gives an equal split on $s+1$ sites. These agree on their common $s$-site links by uniqueness. They define a global bipartition since each pair is consistently coloured and every triple occurs together. Deletion of every site cannot leave equal sizes. In rank three subtract the log of the pair product of the common split. Every link is now additive. The change in log weight on replacing $i$ by $j$ is independent of the two remaining sites by changing them one at a time. These increments add on triples using a common context, hence are differences of fields. Absorb the common constant into the fields.

For the quantitative assertion work first in ranks three and four at fixed $s$. For each choice of balanced partitions the equations saying all link log arrays have those splits modulo fields form one affine linear system. There are finitely many choices. Each inconsistent system has positive minimum residual since linear images are closed. Each consistent system admits corrections bounded by a constant times the residual by a linear right inverse on its image. Proposition \ref{near} therefore gives the assertion for sufficiently small $\epsilon_{s,p}$ in these ranks. For even $s$ apply the rank-three obstruction after fixing any $r-3$ sites and average. Each link occurs equally often. For odd $s$ fix $r-4$ sites and use the rank-four obstruction in the same way. Conversely the listed products have balanced split links by cancellation of the fixed sites into fields.
\end{proof}
\begin{question}
What is the optimal dependence on $m$ of the lower stability constant $c_m$ in Theorem \ref{stable}?
\end{question}
A single very short pair can leave a quotient with $m-1$ points at the preceding threshold. The local linear estimate, in contrast, averages over all mixed quartets. Uniform control must account for the scales at which the short pair separates.

\end{document}